\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[letterpaper,left=0.96in,right=0.96in,top=0.99in,bottom=0.92in,headheight=21pt,headsep=15pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,array,xcolor,fancyhdr,titlesec,tikz,fancyvrb}
\usepackage{lmodern,mathpazo}
\usepackage[scaled=.91]{helvet}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\definecolor{ink}{HTML}{102D43}
\definecolor{sea}{HTML}{006D68}
\definecolor{slate}{HTML}{405867}
\definecolor{rust}{HTML}{A14222}
\definecolor{linegray}{HTML}{C6D4D7}
\definecolor{wash}{HTML}{EDF5F4}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={Who Gets the Next Megawatt?},
pdfauthor={Justin Candler},pdfsubject={Large Loads, Private Procurement, and the Limits of Capacity Market Design in PJM},pdfdisplaydoctitle=true}
\renewcommand{\headrule}{\hbox to\headwidth{\color{linegray}\leaders\hrule height .5pt\hfill}}
\renewcommand{\footrule}{\hbox to\headwidth{\color{linegray}\leaders\hrule height .4pt\hfill}\vskip4pt}
\newcommand{\hfont}{\sffamily\fontsize{8.4}{10}\selectfont\bfseries}
\titleformat{\section}{\color{ink}\fontsize{19}{22}\selectfont\bfseries}{\textcolor{sea}{\thesection}}{.55em}{}
\titleformat{\subsection}{\color{ink}\sffamily\bfseries\fontsize{12.4}{15}\selectfont}{}{0pt}{}
\titlespacing*{\section}{0pt}{0pt}{9pt}
\titlespacing*{\subsection}{0pt}{9pt}{1pt}
\newcommand{\capline}[1]{\par\smallskip{\sffamily\bfseries\small\color{sea}#1\par}\vspace{-2pt}}
\newcommand{\note}[1]{\par{\fontsize{9.0}{11.4}\selectfont\color{slate}#1\par}}
\newcommand{\pro}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\id}[1]{{\small\texttt{#1}}}
\newcommand{\src}[2]{\href{#1}{#2}}
\newcommand{\callout}[1]{\par\smallskip\begingroup\setlength{\fboxsep}{10pt}\colorbox{wash}{\begin{minipage}{\dimexpr\linewidth-20pt}\color{ink}#1\end{minipage}}\par\endgroup}
\newcommand{\refline}[2]{\par\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{\textbf{\color{sea}[#1]}}#2\par}
\newcommand{\newsec}[1]{\clearpage\section{#1}}

\begin{document}
{\sffamily\bfseries\fontsize{9.3}{11}\selectfont\color{sea}RESOURCE ADEQUACY \quad / \quad MARKET DESIGN}\par
\vspace{11pt}
{\color{ink}\fontsize{30}{34}\selectfont\bfseries Who Gets the Next Megawatt?\par}
\vspace{5pt}
{\fontsize{16}{20}\selectfont\itshape\color{slate}Large Loads, Private Procurement, and the Limits of\\Capacity Market Design in PJM\par}
\vspace{11pt}
{\large\bfseries Justin Candler}\quad {\sffamily\small Nous Research \& Technologies}
\vspace{6pt}
{\color{sea}\hrule height 1.1pt}

\vspace{8pt}
{\sffamily\bfseries\color{sea}Abstract}\par
When a large customer buys capacity, how much can the grid count on, and where? We use three PJM capacity auctions to distinguish a new seasonal match, a shift in existing commitments and a change in which project gets built.

With prior awards fixed, adding 500 MW of summer capability to Dominion in 2029/30 can create 31.2--147.5 MW of local annual credit. If 150 MW of local annual capability leaves at the same time and receives no replacement, regional credit rises by 350 MW while local credit falls by 2.5--118.8 MW. These are accounting consequences of a hypothetical intervention. Public simulations narrow the range of possible matches in two earlier auctions.

A second test asks whether a bid that wins the buyer's comparison can also compensate a developer for keeping a transferable input. We characterize the intersection under distinct bidding, settlement and reimbursement rules. A sponsor paying the full premium has no incentive to induce a project that loses value for the contracting parties under the stated commitment model. Sharing the cost can reverse that conclusion.

Two plants newly listed in fixed resource plans have disclosed sales of 2,040 MW for 2029/30. Their contracts provide an external check on a class-based estimate. The records leave the alternative buyer, the committed shares and the effect on new construction unresolved.

\medskip
\callout{\textbf{Implication for auction design.} Before crediting a new purchase, measure what it replaces, identify the feasible alternative for the scarce input and reconcile who pays for each outcome.}

\vfill
\note{\textbf{Keywords}\quad Resource adequacy, large loads, capacity markets, bargaining, fixed resource requirement, partial identification. \quad \textbf{JEL}\quad D44, D47, L94, Q41.}
\clearpage
\setcounter{tocdepth}{1}
\begingroup\setlength{\parskip}{1.3pt}\tableofcontents\endgroup
\vspace{11pt}
{\sffamily\bfseries\large\color{ink}Notation and units}\par
{\small
\begin{tabular*}{\linewidth}{@{}p{.21\linewidth}@{\extracolsep{\fill}}p{.745\linewidth}@{}}
\toprule
Symbol&Meaning\\\midrule
$Q,P$&Regional annual-equivalent award and price in dollars per MW-day.\\
$S_i,W_i$&Existing summer and winter awards in area $i$, including descendants.\\
$R_i,\rho_i,U$&Raw unused offers, exclusive residual, and unused regional winter supply.\\
$X_i,Y_i,g_i$&New summer, new winter and minimum annual match gain in area $i$.\\
$T,\sigma,D$&Class prior credit, share of the regional total, and regional demand at a given price.\\
$a,b,G,H$&Project sizes in MW and operating margins in dollars per day before the special payment.\\
$M,L,t$&Premium paid if B builds, payment portable to A, and cost of reassignment.\\
$\Delta,r,\alpha$&Developers' baseline advantage of A, sponsor's service advantage of B, and sponsor's marginal cost share.\\
$c,Z$&Cash available for a buyout and budget available to induce B.\\
\bottomrule
\end{tabular*}}
\note{ICAP denotes installed capacity. UCAP denotes unforced capacity. All auction volumes are MW UCAP unless marked otherwise. Year pairs refer to delivery years. Amounts in the contract examples use a common daily basis unless discounted over a stated horizon.}
\vfill
\note{The companion archive contains data extracts, working code, formal proofs and a source register. All historical observations are public. The bargaining examples are hypothetical. Section 5 distinguishes them from disclosed sales.}

\newsec{The buyer's counterfactual}
A customer willing to pay \$430 per MW-day can support a project whose costs exceed the ordinary capacity price. If that project uses an input already needed by a larger development, the customer can also change who gets to build. A regional transmission organization (RTO) evaluating separate demand curves for large loads has to answer two questions. How much new capability would the change buy? How much of that capability would count where the customer draws power?

PJM's 2029/30 Base Residual Auction (BRA) makes the distinction consequential. Its Reliability Pricing Model (RPM) secured 131,466.2 MW at \$337.83 per MW-day. The Fixed Resource Requirement (FRR) obligation contributed 10,932.9 MW against a gross target of 158,712.4 MW. The resulting 16,313.3 MW shortfall is a planning comparison. A prediction of outages would require a chronological reliability study [1--4].

\subsection{What a new auction price could reach}
Existing annual offers totaled 131,651.0 MW. All 331.0 summer MW cleared alongside 331.0 of 1,551.5 winter MW. Holding those offers fixed, even an unconstrained buyer has only $131{,}651.0+331.0-Q=515.8$ additional annual MW to buy. PJM's own simulation removing the price collar added 499.4 MW. That leaves just 16.4 MW between the simulated result and the arithmetic limit. The simulation also separated ComEd (\$892.16) and MAAC (\$674.08) from the regional price (\$594.48) [1, Appendix]. A single flat price cannot represent that counterfactual.

The larger question concerns supply that could reach a future auction. Across the two most recent years, the gap grew by 9,482.0 MW. A higher net requirement added 2,630.4 MW, the decline in maximum matchable offers added 6,412.6 MW, and additional unaccepted annual MW contributed 439.0 MW [1,5]. These are accounting identities. A producer deciding where to sell can affect several terms at once.

\subsection{Contributions and scope}
Dynamic capacity-market studies examine incentives across vintages [8]. The reliability literature distinguishes willingness to pay, rationing and the externalities of supply [9,10]. We ask a narrower measurement question. Which parts of the capacity response can observers recover when they know aggregate offers and contractual design but lack individual outside options? We use attainable bounds [13], alternative allocation rules, and a bargaining model in the tradition of Coase [14]. We use earlier auction simulations to restrict the seasonal offer mix and compare plant-level predictions with disclosed sales. We separately examine the consequences of a competing use for the same input. The central identification problem is that an observed sale reveals neither the displaced use nor whether either project required the contract.

\newsec{Which seasonal awards count locally?}
PJM matches summer and winter capability in equal quantities across the region. Within a modeled Locational Deliverability Area (LDA), only the quantity paired inside the area counts toward its local requirement [4, \S5.7.2]. The same MW can therefore contribute to a regional match and fail to increase a local one. A parent includes its children. Adding published LDA totals would count some offers repeatedly.

\subsection{Recovering the feasible set}
For each area subtract cleared annual, summer and winter MW from gross offers. Call this remainder $R_i$. Subtract the remainders of immediate children to get disjoint amounts $\rho_i$. Write $R$ for the regional remainder. All summer offers cleared in each vintage. The residual consists of unused annual capability and $U$ unused winter MW, whose exact locations the tables do not disclose. Annual and winter offers are treated as divisible at displayed precision. We impose no additional unit or portfolio restrictions.

Hold earlier awards fixed and accept $X\le U$ new summer MW across the region. Each exclusive area $j$ supplies $y_j$ new winter MW. Let $Y_i=\sum_{j\subseteq i}y_j$, where the sum includes the area's exclusive residual. A feasible allocation has
\[
 0\le y_j\le \rho_j,\qquad \sum_j y_j=X .
\]
These conditions are sufficient. Allocate $U-X$ further winter MW into the remaining $R-X$ space and label the remainder annual. This constructs a latent offer mix consistent with the published totals. It also explains why the conclusion is conditional on the information set. If the actual mix were known, some constructed allocations could be excluded.

\pro{Proposition 1 (sharp local interval)}For a specified summer allocation, the possible new winter awards in $i$ and the resulting gain are
\begin{align}
 \max\{0,X-(R-R_i)\}\le Y_i &\le \min\{X,R_i\}, \label{proj}\\
 B_i(Y_i)&=\min(S_i+X_i,W_i+Y_i)-\min(S_i,W_i).\label{match}
\end{align}
\textit{Proof.} The rest of the region can take at most $R-R_i$. The area can take at most $R_i$. Fill the inside and outside separately to any split satisfying (\ref{proj}), then complete the latent mix as above. Because (\ref{match}) is nondecreasing, substituting either endpoint attains the corresponding extreme. All steps preserve tenths of a MW. \hfill$\square$

\clearpage
\subsection{Three auctions, three different local opportunities}
Table 1 moves the same 500 MW summer block to each named area in turn. The local-first column adds a selection rule. Even under the least favorable composition, at least $[R_i-(R-U)]_+$ winter MW must already be present inside the area. A buyer who exhausts those offers first guarantees $Y_i\ge\min(X,[R_i-(R-U)]_+)$. No such priority is imposed on the first interval.

\capline{Table 1. Local annual credit from a 500 MW summer addition}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrrrrr@{}}
\toprule
Year&Area&$S_i$&$W_i$&$R_i$&Possible gain&Local-first floor\\\midrule
2027/28&ComEd&99.3&64.1&775.2&0--500&0\\
&Dominion&0.9&38.2&84.0&37.3--121.3&37.3\\
2028/29&ComEd&75.3&124.8&405.8&49.5--455.3&378.5\\
&Dominion&0.3&34.8&91.8&34.5--126.3&49.5\\
2029/30&ComEd&85.4&140.9&682.4&55.5--500&222.1\\
&Dominion&0.3&31.5&116.3&31.2--147.5&31.2\\
&PJM West&89.0&256.4&1,424.4&355.5--500&500\\
&MAAC&241.7&43.1&195.6&0--195.6&0\\
\bottomrule
\end{tabular*}
\note{Sources [1,2,5,6]. Gross offers come from Table 3 of each report. Local awards come from the results workbooks. The comparison uses the original area definitions for each year. Local-first is an assumed preference.}

In Dominion, 31.2 MW of previously unmatched local winter awards can pair immediately with new summer MW. Even assigning all 116.3 MW of local residual to winter yields only 147.5 MW. The local match would leave 352.5 MW of the summer addition without an additional local winter partner. The region can still use the full 500 MW by matching elsewhere.

ComEd illustrates why allocation matters independently of composition. At least $682.4-515.8=166.6$ unused winter MW must be present locally. A regional buyer can skip all of them. Giving them priority raises the floor from 55.5 to 222.1 MW. Ten of the seventeen subregional rows in 2029/30 have zero upper gain under this experiment. They have neither spare cleared winter credit nor positive unaccepted local volume. No observed winter price is needed for this exclusion.

The change in the ComEd upper endpoint between years also cautions against transferring local ratios from one auction to the next. A common profiling rule would have overstated the 2028/29 maximum by 44.7 MW if calibrated to the adjoining years.

\clearpage
\subsection{What a second clearing reveals}
Changing the demand curve while keeping offers fixed can reveal something about the original supply. PJM reports annual awards separately from matched seasonal awards in the actual and simulated clearings for 2027/28 and 2028/29 [5,6,25]. The comparison uses the simulations to recover restrictions on stocks. We then return to the original awards for the summer experiment.

Write $A=R-U$ for unused annual supply, $d_i$ for the change in annual awards in area $i$ when the collar is removed and $e=A-d_{\rm RTO}$. Assume the area's annual offers are unchanged and its post-simulation unused annual supply lies in $[0,e]$. Its original unused annual supply then lies in $[d_i,d_i+e]$. The original unused winter stock $u_i$ must satisfy
\[
 l=\max(0,R_i-A,R_i-d_i-e)\ \le u_i\le\ \min(U,R_i,R_i-d_i)=h.
\]
An empty interval rejects the premises. For $l\le h$ and $0\le X\le U$, the unrestricted award interval conditional on this two-area information is
\[
       \max(0,X-U+l)\le Y_i\le \min(X,h).
\]
Indeed, $Y_i$ needs $u_i\ge Y_i$ and $X-Y_i\le U-u_i$. Any point between the limits works by setting $u_i=\max(l,Y_i)$. The local-first rule has minimum award $\min(X,l)$.

\capline{Table 1a. Local credit for a 500 MW summer block after the second clearing test}
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Area and year & $d_i$ & Winter stock & Local gain & Local-first floor\\\midrule
ComEd 2027/28 &626.4&131.8--148.8&40.5--148.8&131.8\\
Dominion 2027/28 &0&67.0--84.0&37.3--121.3&104.3\\
ComEd 2028/29 &76.8&329.0&49.5--378.5&378.5\\
Dominion 2028/29 &0&91.8&34.5--126.3&126.3\\\bottomrule
\end{tabular*}}
\note{Sources [5,6,25]. Each row uses the focal area and regional margin separately. These are outer bounds when other areas' restrictions also apply. Appendix A documents a 0.3 MW discrepancy and a workbook label conflict.}

In 2027/28 the simulated annual award rises by 792.6 MW against 809.6 MW previously unused. Even if the entire remaining 17.0 MW were in ComEd, at least 131.8 MW of its original unused stock would have to be winter supply. The rest of PJM could then supply at most $591.3-131.8=459.5$ MW, forcing 40.5 MW into ComEd.

In 2028/29 the regional annual increase equals the whole 76.8 MW remainder. All of the increase is in ComEd. Dominion's unused volume must therefore be winter supply under these assumptions. Priority raises its guaranteed credit from 49.5 to 126.3 MW. Letting the inferred local annual change err by up to 25 MW lowers this guarantee to 101.3 MW. In ComEd the same relaxation widens the upper gain to 403.5 MW.

\clearpage
\subsection{When regional credit rises and local credit falls}
An award can replace an existing annual resource. To measure the change, let $a_i$ and $f_i$ be annual credit withdrawn and replaced inside area $i$, and let $a_R,f_R$ denote their regional counterparts. Hold other awards and eligibility fixed. Assume $X$ summer MW match regionally, with local quantities as in (2). Net changes are
\[
        N_R=X-a_R+f_R,\qquad N_i(Y_i)=B_i(Y_i)-a_i+f_i.
\]
Annual withdrawals do not free seasonal partners in this experiment. A replacement counts only where it qualifies. The formulas describe awarded capacity. They say nothing directly about the probability of an outage.

\pro{Proposition 1a (net local loss)}Let $[y_-,y_+]$ be a nonempty interval of feasible winter awards with both endpoints attainable. Regional credit rises and local credit falls for \emph{every} allocation exactly when
\[
                 a_R<X+f_R \qquad\text{and}\qquad B_i(y_+)+f_i<a_i.
\]
For a loss under \emph{some} allocation replace $y_+$ by $y_-$. At equality in the local condition an endpoint has zero net change. Both statements follow by monotonicity and attainment.

\capline{Table 1b. Net credited capacity for a 500 MW summer addition, no replacement}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrr@{}}
\toprule
Withdrawn locally & Region & Dominion & ComEd\\\midrule
0 & $+500$ & $31.2$ to $147.5$ & $55.5$ to $500$\\
50 & $+450$ & $-18.8$ to $97.5$ & $5.5$ to $450$\\
150 & $+350$ & $-118.8$ to $-2.5$ & $-94.5$ to $350$\\
250 & $+250$ & $-218.8$ to $-102.5$ & $-194.5$ to $250$\\\bottomrule
\end{tabular*}
\note{The entire block and the withdrawal are assigned to one area at a time. Each row holds all other awards fixed. All values are MW UCAP. The quantities withdrawn are scenarios.}

With all withdrawals in Dominion, $147.5<a_i<500$ gives the strict reversal. Replacing the 150 MW elsewhere restores regional credit to 500 MW while leaving local losses intact. Replacing half inside Dominion moves the local range to $-43.8$ through $72.5$ MW. The location of replacement can matter as much as the nominal volume.

PJM received only 331 MW of summer offers in 2029/30, all demand response (DR) [1, Tables 8--9]. Subtracting summer awards from total DR leaves 649.4 MW of annual DR in Dominion and 1,099.4 MW in ComEd. The 500 MW experiment is 151\% of the regional summer book. At additions of 50, 100 and 250 MW the Dominion gross ranges are 31.2--50, 31.2--100 and 31.2--147.5 MW. No withdrawal smaller than either of the first two blocks forces a local loss at every allocation. These stock comparisons establish scale, leaving participation and substitution rates unknown.

\clearpage
\subsection{What can be delivered together?}
Separate maxima can require different hidden stocks. For simultaneous targets $g_i$, define $m_i=\min(S_i,W_i)$. Each target requires both $S_i+X_i\ge m_i+g_i$ and $Y_i\ge m_i+g_i-W_i$. An analyst may additionally restrict the cumulative winter award to at most $C_i$. Such a restriction could represent an eligibility screen. No electrical transfer limit is inferred from it.

\pro{Proposition 2 (nested feasibility)}Reject a failed summer inequality. Otherwise compute the following endpoints from leaves to root, with $C_i=R_i$ by default and children indexed by $j$.
\[
 \ell_i=\max\{0,m_i+g_i-W_i,\textstyle\sum_j\ell_j\},
 \qquad h_i=\min\{C_i,\rho_i+\textstyle\sum_jh_j\}.
\]
The targets are attainable together exactly when every interval is nonempty and the regional interval contains $X\le U$.

\textit{Proof.} Each leaf has a continuously selectable exclusive amount from zero to $\rho_i$, intersected with its own restrictions. At a parent, any total between the sum of child minima and the sum of maxima plus $\rho_i$ can be reached by starting at the minima and filling remaining space. Intersect with the parent's own interval. Apply this rule up the tree and distribute $X$ back down. Complete the latent stock as in Proposition 1. \hfill$\square$

\capline{Table 2. Greatest common local gain, 250 MW added in each area}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Limit on new winter MW&2027/28&2028/29&2029/30\\\midrule
No additional limit&121.3&126.3&147.5\\
ComEd at zero&0&49.5&55.5\\
ComEd at 100&100&126.3&147.5\\
PJM West at 100&---&---&Infeasible\\
PJM West at 200&---&---&147.5\\\bottomrule
\end{tabular*}
\note{The common gain is the maximum of the smaller of the ComEd and Dominion gains. Dashes denote a parent absent from those auctions. Infeasible means the full regional 500 MW cannot be paired.}

Outside PJM West only $1{,}736.3-1{,}424.4=311.9$ MW remain. A 500 MW regional match therefore requires 188.1 MW inside that parent. ComEd itself needs only $147.5-55.5=92.0$ new winter MW to tie Dominion. The distinction explains the reversal in Table 2. If 750 MW of regional winter supply instead leave, even the regional maximum falls to $1{,}220.5-750=470.5$ MW.

\newsec{From an obligation to a demand curve}
A separate demand curve for a large load such as a data center requires a choice of scale. A project's nameplate load, its contribution to a load-serving entity's peak, and its allocated capacity obligation have different units or institutional meanings. Using the entire forecast adjustment as a customer's claim can give an offer access to a much larger market than that customer represents.

\subsection{A reconstruction from the actual workbook}
Let $p_z$ denote a zone's weather-normalized coincident peak, $f_z$ its preliminary forecast and $j_z$ its RPM load adjustment. Write $b_z$ for the base zonal scaling factor and $F=0.9232$ for the forecast pool requirement. Under Manual 18's adjustment convention [4, \S\S7.3--7.5], the implied adjustment to Obligation Peak Load (OPL) and the base UCAP obligation satisfy
\[
 \lambda_z=j_z\frac{p_z}{f_z-j_z},\qquad O_z=(p_z+\lambda_z)b_zF.
\]
With unrounded workbook factors, this reconstructs each of 21 published base obligations to within $10^{-7}$ MW and their sum to $Q$ [2]. The workbook supplies the scaling factors. The calculation reconciles the published factors. It relies on the underlying peak forecasts. Final daily obligations depend on later scaling and actual load assignments.

\capline{Table 3. Alternative measures of demand for the special class}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Zone&$j_z$&$b_zF$&$O_z$&$\lambda_z b_zF$&$500b_zF$\\\midrule
ComEd&3,128.0&.78967&17,643.7&2,569.0&394.8\\
Dominion&8,213.0&.76412&24,090.9&6,745.2&382.1\\
AEP&4,620.1&.79760&13,789.9&3,794.4&398.8\\\bottomrule
\end{tabular*}
\note{The adjustment column is in forecast MW. The last three columns are base MW UCAP. The final column assumes 500 MW of OPL. The AEP row uses RPM inputs after the FRR adjustment. Source [2], BRA Load Pricing Results, rows 44--64.}

The last three columns specify progressively narrower claims. Only the total obligation is a published allocation. The middle measure isolates an arithmetic component that can cover many projects and other forecast changes. The customer case fixes 500 MW of OPL as a controlled example. No individual customer has been identified.

Under a bring-your-own-power (BYOP) arrangement, let $h$ be the fraction of the hypothetical obligation served privately and $\beta$ the fraction of that relief restored by a backup requirement. The experiment assigns $T=500b_zF[1-h(1-\beta)]$ to the special curve. Actual netting requires eligibility and metering. Treating backup as free would silently reduce the quantity the system must cover.

\clearpage
\subsection{Four ways to implement the same request}
Define $D(k)$ as the rightmost quantity on the regional variable resource requirement curve at price $k$. For the range used here, the capped curve leaves its plateau at $(149{,}491.7,337.83)$ and passes through $(149{,}996.2,297.24)$ and $(152{,}576.5,181.91)$ [3]. Linear interpolation gives $D(330)=149{,}589.02$. Above the cap, demand is zero.

Assign class share $\sigma=T/Q$ and lock prior credit $T$. A block asks $k$. A vertical uplift $d$ changes willingness to pay. A horizontal extension $u$ expands demand at eligible prices. The maximum additional MW that the class can take, before checking location, is
\[
 K=\begin{cases}
 [\sigma D(k-d)+u-T]_+, & k\le P+d,\\
 0,&k>P+d .
 \end{cases}
\]
Pure proportional splitting uses $d=u=0$ and preserves aggregate demand at every price. A horizontal extension alone still cannot reach \$430. Alternatively a separately funded procurement target $J$ accepts up to $\min(T,J)$ when the offer clears its own price test. It pays for incremental supply against a separate target. It does not inherit the proportional residual. The buyer can also require that the added MW count locally.

\capline{Table 4. MW available to a divisible 500 MW offer at \$430}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
&\multicolumn{2}{c}{500 MW OPL}&\multicolumn{2}{c}{Adjustment component}\\
Design&ComEd&Dominion&ComEd&Dominion\\\midrule
Proportional split&0&0&0&0\\
Horizontal addition of 500&0&0&0&0\\
Vertical uplift of \$100&54.4&52.7&354.1&500.0\\
Separate target of 250 at \$430&250.0&250.0&250.0&250.0\\\bottomrule
\end{tabular*}
\note{A \$100 uplift permits \$430.83. The separate purchase is limited to \$430 in this example. No onsite relief applies in the table. The separate design assumes full eligibility.}

An indivisible 250 MW project needs $T\ge 250Q/(D(330)-Q)=1{,}813.54$ MW in the vertical design. Both adjustment components qualify. Neither customer does. With half the obligation privately covered and no backup, the ComEd adjustment component falls below the threshold while Dominion remains above it. Full backup restores the original comparison. A local-only seasonal target in Dominion faces the additional 147.5 MW upper bound from Table 1 even if the buyer can afford all 250 MW.

\pro{A credit reassignment}With $\sigma$ fixed, moving $\delta$ MW of prior credit from the class to other buyers preserves $Q=(T-\delta)+(Q-T+\delta)$. A block of size $b>0$ now needs $\delta\ge b-\sigma D(330)+T$. The customer examples reach 250 MW after 195.57 MW in ComEd or 197.33 MW in Dominion, to two decimals. Other buyers have sufficient headroom in the proportional ledger. The reassignment alone creates no supply.

\clearpage
\subsection{When the buyer sees both bids}
A separate curve can change payments without changing which project is accepted. To test this, suppose the ordinary increment is valued at $P$ throughout the range of interest. A special tranche values at most $K$ eligible MW at an extra $d$. Binary choices $i,j$ select projects A and B with sizes $a,b$, asks $k_A,k_B$ and eligibility indicators $e_A,e_B$. Compare all feasible choices using the score
\[
 (P-k_A)ai+(P-k_B)bj+d\min\{K,e_Aai+e_Bbj\}.
\]
The buyer selects the highest score, favoring more MW at equality. Exclusive access imposes $i+j\le1$. This is a block approximation with a common supply book. Prices on the actual sloping segment would require integrating marginal value. The score omits settlement transfers and unit-specific performance costs.

\pro{Proposition 3 (comparison under common eligibility)}If $a>b>0$, $k_A<P$, $k_A<k_B$, and A is at least as eligible as B, the buyer selects A under exclusive access. Indeed, the difference in the ordinary parts is
\[
 (P-k_A)(a-b)+(k_B-k_A)b>0 .
\]
The bonus difference is nonnegative. A also beats abstention. This argument extends to any common incremental value function whose slope is at least $P$ over the comparison range.

Take $a=500$, $b=250$, $k_A=320$, $k_B=430$, $K=250$ and $d=100$. If both qualify, A's score is \$33,915 per day and B's is \$1,957.50. If only B qualifies, A's score is still \$8,915. At these asks, B alone overtakes A only with a B-specific uplift above \$127.83 per MW-day on the entire 250 MW. With independent access and only B eligible, the buyer selects both and procures 750 MW. If both are eligible, A exhausts the valuable tranche and adding B lowers the score.

\callout{\textbf{The key timing assumption.} A buyer who can compare two executable bids has a different choice from one facing a project-specific contract already signed by the holder of a scarce input. In the latter case the price needed to release that input depends on the holder's private operating margin.}

The next section uses \$430 as B's all-in receipt and \$390 as its operating hurdle. In this section \$430 was a bid. Distinguishing the two is essential. The buyer's score deducts the bid, while the developer decides whether to build by comparing its receipt to its own costs.

\newsec{A transferable right and a conditional payment}
Consider a site option, equipment reservation or other private input needed by two projects that cannot both use it. The current holder B can sell to A. We assume the input is transferable and that A can use it after incurring a real daily-equivalent cost $t\ge0$. PJM's own assignment procedures distinguish transfers of ownership from changes to a facility [15]. An approved assignment of a particular project would not establish that a different, larger project could inherit its studies. This model requires separate evidence of substitutability before application to an actual development.

\subsection{Timing and outside options}
The buyer can sponsor B. The developers observe the contract, then bargain over the input. Finally one builds or the site remains idle. Ordinary operating margins are $G=a(P-k_A)$ and $H=b(P-k_B)$, where $k_A,k_B$ now denote economic hurdles. B receives a total premium $M$ if it builds and A can carry $L$ of that payment to its own project. A transfer price is a payment between developers. Only $t$ consumes resources. B retains the input if the gains from trade are zero.

\pro{Theorem 1 (transfer and displacement)}Let $a>b>0$, $G-t>0$ and $L\ge0$. Put $\Delta=G-H-t$. Relative to no premium, B replaces A exactly when
\begin{equation}
                    0<\Delta\le M-L . \label{switch}
\end{equation}
This condition permits costless resale. With a portable lump sum $L=M$ the ranking is unchanged. With the same nonnegative premium per MW available to each developer, the larger project gains weakly more and cannot be displaced by that premium.

\textit{Proof.} Without support A can purchase the input at a price strictly between $\max(0,H)$ and $G-t$ exactly when $\Delta>0$. After support, A can pay up to $G+L-t$ and B can retain $\max(0,H+M)$. Since the former is positive, resale fails exactly when $G+L-t\le H+M$. Rearrangement proves (\ref{switch}). Equal lump sums cancel. For a common rate $\delta\ge0$ the advantage of A increases by $(a-b)\delta$. \hfill$\square$

The theorem characterizes feasible strict trades under complete information and divisible money. It assumes parties exhaust those gains. It makes no prediction about the split of rents. If B would release the right at equality, the switch inequality becomes strict on the upper side, with baseline equality separately assigned to A. At cent precision a strictly profitable bilateral trade requires at least two cents between integer reservation prices.

\clearpage
\subsection{Who can finance the release?}
Let $r$ be the sponsor's value of B's service relative to A's, excluding premium payments. Allow $r$ to be negative. Define $A_0=G+L-t$, $B_0=H+M$ and $s=M-L-r$. When switching to A the sponsor saves $M-L$ but gives up service advantage $r$. It can therefore contribute at most $s$ without losing. Assume $B_0\ge0$, so retaining B is a credible alternative.

\pro{Theorem 2 (finite sponsor and pooled bargaining)}Suppose A pays $x$ and the sponsor contributes $y$ directly to B. Both developers require a strict gain and the sponsor accepts a weak gain. For $A_0>0$, $s\ge0$ and cash limit $c\ge0$, an agreement exists precisely when
\begin{equation}
              r<\Delta\qquad\text{and}\qquad M-L-\Delta<c. \label{cash}
\end{equation}
If all signed transfers are allowed and there is no cash limit, the first inequality alone is necessary and sufficient.

\textit{Proof.} Feasible payments obey $0\le x<A_0$, $0\le y\le\min(s,c)$ and $B_0<x+y$. Hence $B_0<A_0+\min(s,c)$. Conversely, set $y=\min(s,c)$ and choose $x$ halfway between $\max(0,B_0-y)$ and $A_0$. Expanding the minimum yields (\ref{cash}). With unrestricted transfers let the sponsor pay $y$ to A, who pays $x$ to B. Then $B_0<x<A_0+y$ and $y\le s$. The interval is nonempty for some $y$ exactly when $B_0<A_0+s$. Substitution cancels both contract payments. \hfill$\square$

The service advantage is the quantity that remains after full bargaining. If the customer is indifferent between projects before payments, its avoided payment can finance a release whenever A was preferred at baseline. A large cash budget cannot overcome a service advantage $r\ge\Delta$. A sponsor who lacks the authority to redirect an avoided payment may face the opposite problem. The projects have positive joint gains but no admissible financing arrangement.

\subsection{Where the welfare claim stops}
The contracting parties may exclude other customers, private lenders or a party bearing congestion risk. Let $V$ value one MW of equivalent service and let $E$ denote the external advantage of B. The social difference favoring A is $a(V-k_A)-b(V-k_B)-t-r-E$ if $r$ is an additional service value. With $V\ge k_A$, $k_A<k_B$ and $t=r=E=0$, A strictly dominates. Output alone cannot establish this ranking for differentiated service.

\clearpage
\subsection{Can the sponsor rationally cause the displacement?}
The strongest objection to an imposed premium is that a buyer who pays for it can simply decline. Give the sponsor a budget $Z$ for a B-only contract. The sponsor bears fraction $\alpha\in[0,1]$ of every dollar, with the remainder charged elsewhere. It can choose $M$ before the developers bargain and prefers no contract at equal payoff. Take $\Delta>0$, $G-t>0$, and $L=0$. Once signed, the payment is conditional on B building. The sponsor cannot renegotiate it in this stage.

\pro{Theorem 3 (endogenous commitment)}A strictly profitable inducement exists exactly when $Z\ge\Delta$ and $r>\alpha\Delta$. The sponsor can rationally induce B while the full-cost comparison of developers and service value favors A exactly on
\begin{equation}
 Z\ge\Delta,\qquad \alpha\Delta<r<\Delta . \label{wedge}
\end{equation}
For $\alpha=1$ this interval is empty.

\textit{Proof.} Any successful premium must reach $\Delta$ by Theorem 1. The least costly one is $\Delta$ under B's tie priority. The sponsor's best gain from inducing B is therefore $r-\alpha\Delta$. A has higher combined value after charging the whole premium to the purchasing side exactly when $\Delta>r$. Intersect the inequalities. \hfill$\square$

\begin{center}
\begin{tikzpicture}[x=7.75cm,y=2.32cm,font=\sffamily\small]
\fill[wash] (0,0)--(1,1)--(0,1)--cycle;
\fill[orange!10] (0,1) rectangle (1,1.32);
\draw[thick,ink] (0,1.35)--(0,0)--(1.03,0);
\draw[thick,sea] (0,0)--(1,1);
\draw[dashed,rust] (0,1)--(1,1);
\draw[slate,densely dotted] (.5,0)--(.5,1.3);
\fill[rust] (.5,.54651) circle (2pt);
\node[anchor=east,text=ink] at (-.015,1.28) {$r/\Delta$};
\node[anchor=east] at (-.015,1) {1};
\node[anchor=east] at (-.015,0) {0};
\node[below] at (.5,0) {0.5};
\node[below] at (1,0) {1};
\node[below] at (.5,-.17) {Sponsor's share of the premium, $\alpha$};
\node[sea] at (.26,.78) {Cost sharing favors B};
\node[ink] at (.76,.25) {A remains};
\node[rust] at (.5,1.16) {B has the higher combined value};
\end{tikzpicture}
\end{center}
\note{\textbf{Figure 1.} With sufficient budget, the shaded triangle shows disagreement between the sponsor and the full-cost comparison. The point represents a \$12,000 daily service advantage, $\Delta=\$21,957.50$ and 50\% cost sharing. At the upper boundary the full-cost comparison ties.}

A useful policy distinction follows. A buyer who voluntarily pays the full bill and still prefers B has revealed a service advantage large enough to cover the lost developer margin under these assumptions. An administrator reimbursed for some of that bill faces a different threshold. Establishing actual cost incidence is therefore necessary before attributing an inefficient choice to a class curve.

\clearpage
\subsection{Two counterexamples and the price of reversal}
Use the auction price only as a reference, $P=\$337.83$. A offers 500 MW with a \$320 hurdle. B has a \$390 hurdle and can secure \$430 per MW-day. Its incremental payment is $M=b(430-P)$. Begin with $t=L=0$. The ordinary profit of A is \$8,915 per day. B bases its reservation price on the profit it can retain after costs.

\capline{Table 5. A resale decision changes with the size of B}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
$b$&$k_A$&$G$&$H+M$&Sale gain&Break price for B\\\midrule
100&325&6,415&4,000&2,415&454.15\\
100&320&8,915&4,000&4,915&479.15\\
250&325&6,415&10,000&$-3,585$&415.66\\
250&320&8,915&10,000&$-1,085$&425.66\\\bottomrule
\end{tabular*}
\note{Size in MW. Rates in dollars per MW-day. Profit and sale gain in dollars per day. Break price $k_B+(G-t)/b$ assumes a project-specific payment with no portable dollars.}

The first row overturns the 400 MW loss obtained if a 100 MW project could refuse all transfers by assumption. Both developers can gain from resale. At a \$320 hurdle the parties can divide \$4,915 per day, enough to absorb costs strictly below that amount. A rule preventing comparison of private alternatives is decisive for this example.

The last row is different. B can retain \$10,000. No A-funded payment makes both developers better off. Here $H=-\$13{,}042.50$, $M=\$23{,}042.50$ and $\Delta=\$21{,}957.50$. A cash contribution of \$1,085 leaves a tie. A contribution of \$1,086 allows A to pay \$8,914.50, leaving each developer fifty cents better off. At $r=0$ the sponsor saves more than it contributes. Portability above $1{,}085/23{,}042.5=4.709\%$ also restores A without sponsor cash.

\pro{A demand-side test}At \$430 the fraction of B's output earning the premium matters. If the balance earns $P$, the continuous minimum paid volume to keep B is $\Delta/(430-P)=238.23$ MW after rounding, or 238.3 MW on a tenth-MW grid. The individual customer in Table 4 falls far short. A 250 MW target reaches it. With B alone eligible and the input shared, the joint buyer in Section 3 still chooses A. The loss arises when B secures the conditional contract before both alternatives are compared.

\clearpage
\subsection{Can a winning bid also keep the right?}
Suppose an administrator ranks bids and a sponsor must consent to a contract. The winning developer still has to prefer building to selling its input. These are three distinct decisions. Consider mutually exclusive projects with A executable and positive under both the administrator's score and its developer's operating margin net of transfer cost. Both projects have already passed the relevant quantity and location tests.

Let $g$ be A's score, $V_B$ the bonus scored on B and $i\ge0$ the amount by which B's total bid exceeds its ordinary revenue. B scores $V_B-i$. Its settlement premium is $M=i+h$, where $h$ is a fixed difference between payment and the premium implicit in the bid. A payment following the right to A is $L\ge0$. A score tie favors A and a developer tie keeps the right with B. Suppose the sponsor compares B with funding A at $L$, pays share $\alpha\in[0,1]$ of either premium, has gross budget $Z$, and requires a strict gain. We take $M\ge L$ whenever B retains the right. For $L>0$ the fallback pays A, whereas declining all sponsorship would leave A unpaid.

\pro{Theorem 4 (joint acceptance)}For $\Delta=G-H-t>0$, define $i_0=\max\{0,\Delta+L-h\}$. A nonnegative incremental bid that wins, keeps the right, receives a nonnegative premium within budget and secures sponsor consent exists exactly when
\begin{equation}
 i_0<V_B-g,\qquad i_0+h\le Z,\qquad \alpha(i_0+h-L)<r.\label{jointoffer}
\end{equation}
\textit{Proof.} Winning requires $i<V_B-g$. Retention requires $H+i+h\ge G+L-t$, hence $i\ge i_0$. At $i_0$ the premium is at least $\Delta+L$. Both the gross payment and the sponsor's cost are weakly increasing in $i$, so failure of any test at $i_0$ rules out all larger bids. Conversely $i_0$ itself works if all three hold. \hfill$\square$

For the 250 MW case let B alone earn $d$ across its entire award. Put $V_B=250d$, $g=8{,}915$, $L=h=t=0$ and $i=250(k-337.83)$ for a bid $k$. Before budget and consent, B must satisfy
\[
           425.66\le k < 302.17+d.
\]
At $d=100$ the buyer accepts only bids below \$402.17. B needs at least \$425.66 to keep its right. A \$390 bid would win with a score of \$11,957.50 but would leave B zero developer margin if paid as bid. Only $d>123.49$ opens the interval. At \$123.49 the common boundary fails because A wins the score tie.

The result is conditional on settlement. An external payment of \$6,000 per day outside the score lowers the retention bid by \$24 per MW-day, to \$401.66. The interval reopens at the original \$100 uplift. Charging that payment in the score as well eliminates this advantage. The calculation concerns feasibility, without asserting how developers would choose bids.

\clearpage
\subsection{Who can use an avoided payment?}
A sponsor may have the authority to sign a premium contract but receive only part of the saving if it cancels. Reopen bargaining after signing. Assume that the sponsor keeps share $\alpha$ of avoided payments, pays any new contribution in full, and cannot impose a charge on the party financing the rest. The most it can pay for a release is
\[
                 s_\alpha=\alpha(M-L)-r.
\]
The buyer who signs, the administrator who scores the bids and the payer of the balance need not be the same entity.

\pro{Corollary 4a (financing after cost sharing)}Let $G+L-t>0$, $H+M\ge0$ and $c\ge0$. With nonnegative payments, weak sponsor participation and strict gains for both developers, a release exists exactly when
\[
 s_\alpha\ge0,\qquad M-L-\Delta<c,\qquad
 r+(1-\alpha)(M-L)<\Delta .
\]
\textit{Proof.} Substitute $s_\alpha$ in the feasible-payment argument of Theorem 2. When $s_\alpha\ge0$, the test $H+M<G+L-t+\min(s_\alpha,c)$ splits into the last two inequalities. When $s_\alpha<0$ even a zero contribution violates participation. \hfill$\square$

A sponsor that strictly prefers B under (\ref{jointoffer}) has $s_\alpha<0$. Because B also retains the right, even signed transfers among these three parties cannot reverse the allocation. If the other payer joins and can redirect its entire saving, the combined willingness rises by $(1-\alpha)(M-L)$. Under unrestricted pooling the criterion returns to $r<\Delta$. This comparison requires the other payer to value only the payments it avoids.

\capline{Table 5a. Financial authority and the release decision}
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrl@{}}
\toprule
Party retaining the saving & Available saving net of $r$ & Cash limit & Release\\\midrule
Half payer & $-478.75$ & 1,086 & No\\
Full payer & 11,042.50 & 1,085 & No, tie\\
Full payer & 11,042.50 & 1,086 & Yes\\
Both payers together & 11,042.50 & Unrestricted & Yes\\\bottomrule
\end{tabular*}}
\note{Dollars per day. Hold the signed contract fixed with $M=23{,}042.50$, $L=t=0$ and $r=12{,}000$. The full payer would prefer declining this particular contract ex ante. The table conditions on its existence.}

The administrator's score can conceal this difference. A rate design that separates the charge by class needs a parallel description of who receives a refund and who can redirect it. Observing the bill's average allocation cannot establish the marginal share of a payment that would be avoided.

\clearpage
\subsection{Stress tests that can change the sign}
The example is a statement about a region of parameters. It is inappropriate to treat a share of arbitrarily spaced examples as a market frequency. We therefore report boundaries, give adverse cases, and keep all numerical rows with the study.

\pro{Uncertainty}For a rectangle $\Delta\in[d_0,d_1]$, $M-L\in[w_0,w_1]$, displacement holds throughout exactly when $d_0>0$ and $d_1\le w_0$. Necessity uses the attainable corners. With correlated inputs the correct test takes the minimum of $\Delta$ and the maximum of $\Delta-M+L$ over their joint support. For example, vary $P$ from 337 to 338, the two hurdles by $\pm0.50$ around 320 and 390, B's receipt by $\pm0.50$ around 430, and transfer cost from zero to \$50 per day. Checking the affine margin at all corners gives a minimum B retention advantage of \$500. Raising the upper price to 340 admits a \$500 advantage for A at $k_A=319.50$, $k_B=390.50$, receipt 429.50 and zero cost.

\pro{Partnership and competition}A joint venture that preserves fraction $\phi$ of B's payment and incurs an extra cost $J$ can deliver A precisely when $\phi M>1{,}085+J$ in the last row of Table 5. Five percent works at zero cost but fails with \$1,000 of daily integration expense. A competitive sale to the developer with the largest executable private margin selects B if the payment remains exclusive. With a third bidder offering \$12,000 of margin for 350 MW, that bidder wins both before and after the premium. With independent inputs both projects can build and entry rises from 500 to 750 MW.

\pro{Duration and exit}Discount annual flows at 5\% over five years, with 365 paid days per year and first payment at time zero. A yields \$14.79 million. B yields \$16.59 million if support lasts all five years but only \$2.41 million with three years of support and two years of compulsory operation at $P$. If B may retire after year three, it yields \$10.44 million. A two-year delay reduces A to \$8.44 million, so exit flexibility changes the winner. These are comparisons of assumed cash flows, with no terminal values or claim about actual contract lives.

\pro{Information}A buyer forecasting a \$320 hurdle sees a \$1,085 release deficit. An actual cost of \$317 gives A a margin of \$10,415 and reverses the conclusion. Without a competing offer or evidence of its cost, even the sign of additionality can be uncertain. Section 5 asks which of these ambiguities the public records narrow.

\begin{center}
\begin{tikzpicture}[x=.174cm,y=.64cm,font=\sffamily\footnotesize]
\foreach \x in {390,400,410,420,430,440,450}{
 \draw[linegray,thin] (\x,-.1)--(\x,4.45);
 \node[below,text=slate] at (\x,-.1) {\x};
}
\node[anchor=east,text=ink] at (388,3.9) {\$100 uplift};
\node[anchor=east,text=ink] at (388,1.5) {\$150 uplift};
\foreach \y/\k in {4/402.17,1.6/452.17}{
  \draw[sea,line width=2.9pt] (390,\y)--(\k,\y);
  \draw[sea,fill=white,line width=.9pt] (\k,\y) circle[radius=2.6pt];
  \draw[ink,line width=2.9pt] (425.66,\y-.64)--(453,\y-.64);
  \fill[ink] (425.66,\y-.64) circle[radius=2.7pt];
}
\draw[rust,thin,<->] (402.17,3.62)--(425.66,3.62);
\node[above,rust] at (413.915,3.68) {23.49 gap};
\node[above,sea] at (438.915,1.77) {26.51 overlap};
\draw[sea,line width=2.7pt](390,-1.3)--(393,-1.3);
\node[anchor=west,text=ink]at(394,-1.3){B wins the score};
\draw[ink,line width=2.7pt](423,-1.3)--(426,-1.3);
\node[anchor=west,text=ink]at(427,-1.3){B keeps the right};
\end{tikzpicture}
\end{center}
\note{\textbf{Figure 2.} B's bid in dollars per MW-day under pay-as-bid settlement. Within the displayed range the open circle excludes the buyer's score tie and the filled circle includes the developer's retention tie. The intervals test the first two decisions before sponsor consent or budget.}

\newsec{Which resources changed channels?}
PJM reports that resources moved from RPM to FRR commitments above the obligation to serve demand beyond the current forecast [1]. That institutional account motivates a sharper question. Can newly appearing names on the FRR list explain the aggregate increase on their own? We test this implication without inferring buyers from plant names.

\subsection{Two measures of the change}
Table 6 of the auction report combines RPM offers with FRR commitments, including amounts above obligation. Table 5 gives raw RPM offers. Their difference recovers an implied FRR amount on the same reporting basis. The raw total includes both sides of a seasonal match. For a cross-check using cleared quantities, we therefore add matched summer capability back to the annual-equivalent award.

\capline{Table 6. Reconciling the two procurement channels}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Quantity&2028/29&2029/30&Change\\\midrule
Combined raw UCAP&150,790.0&148,800.0&$-1,990.0$\\
Raw RPM UCAP&139,594.6&133,533.5&$-6,061.1$\\
Implied FRR UCAP&11,195.4&15,266.5&4,071.1\\
FRR obligation&10,863.8&10,932.9&69.1\\
Above obligation&331.6&4,333.6&4,002.0\\\midrule
FRR commitments, ICAP&13,765.6&19,456.7&5,691.1\\
\bottomrule
\end{tabular*}
\note{Sources [1,5]. Combined totals are reported to whole MW. The final line comes directly from Table 4 and uses a different capacity measure.}

Using the cleared side and replacing published totals by sums of rounded fuel rows gives four changes above obligation spanning 4,000.8--4,002.4 MW. This range measures sensitivity to rounding and table choice. It offers no confidence interval for a causal effect. In particular, a transfer between channels can reduce RPM offers while leaving combined supply unchanged. Combined raw supply itself fell by 1,990 MW.

The DR component of implied FRR falls from $7{,}365-7{,}017.4=347.6$ to $6{,}442.1-6{,}164.1=278.0$ MW. Other resources therefore rise by about 4,140.7 MW UCAP. This subtraction uses the same raw basis throughout. The ICAP row instead concerns generation excluded for FRR [1, Table 4 and accompanying text]. We compare it with generation inventories below, preserving differences in dates, ratings and committed shares.

\clearpage
\subsection{A resource panel with visible unmatched records}
We matched each dated FRR roster to that delivery year's existing capacity inventory [7,16]. The inventory reports summer ICAP and excludes external generation, demand resources and qualifying transmission upgrades. The roster allows a plant with only part of its UCAP committed to FRR to offer eligible residual capacity to RPM. Appearing in both files therefore cannot establish a sale or a switch of the whole plant.

\capline{Table 7. Resource-name transitions and summer ICAP}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Year&Roster&Matched&Added / lost&Added ICAP&Lost ICAP\\\midrule
2027/28&88&84&---&---&---\\
2028/29&101&97&14 / 1&1,589.6&1,317.5\\
2029/30&119&110&26 / 8&3,127.3&343.0\\\bottomrule
\end{tabular*}
\note{Counts refer to names, which may group several units. ICAP includes only exact inventory matches among additions and losses, using current and prior ratings respectively. No zero rating is imputed for an absent name.}

Eighteen of the 26 additions in 2029/30 match in both inventories with unchanged ratings. Seven combined-cycle entries account for 2,653.4 MW. Guernsey County 1--3 contribute 1,784.6 MW and Waterford 1--4 another 868.8 MW. Guernsey began commercial operation in 2023 [17]. The Waterford operator describes three gas turbines and a steam turbine [18]. These checks support an existing-plant interpretation. They do not establish ownership of a capacity commitment. The previous transition provides a useful control. Thirteen of fourteen additions also had unchanged ratings, yet aggregate FRR ICAP fell by 606.6 MW from 2027/28 to 2028/29 [1].

\pro{A conditional exclusion}Even assigning every matched addition its entire summer rating, and ignoring all losses, leaves $5{,}691.1-3{,}127.3=2{,}563.8$ MW to explain outside that group. At half assignment the residual is 4,127.45 MW. Raising every matched rating by 20\% still leaves 1,938.34 MW. These are bounds under stated rating ceilings. They allow changes in continuing shares, the eight unmatched additions, unlisted categories or different rating dates.

A second check multiplies matched additions by the corresponding class ratings [19]. It yields an index of 2,286.7 MW at full participation. Wind can use an effective nameplate basis and individual performance adjustments are absent. Individual UCAP may differ in either direction. The installed-capacity comparison carries the exclusion.

\clearpage
\subsection{A contract-level check at Guernsey and Waterford}
For two plants we can compare the class calculation with a separately disclosed quantity. On November 9, 2026, subsidiaries of Talen Energy agreed to sell capacity to an investment-grade counterparty [21,22]. The agreements cover 750 MW of Guernsey UCAP for seven delivery years and its remaining 588 MW for one. Waterford committed its available UCAP for three years, reported as 702 MW. All three terms start with 2029/30.

The agreements predate the November 10 FRR list by one day. Their disclosure follows the list and precedes the auction results. The filing and issuer announcement describe the same transactions. The list names resources and the disclosures report sales. Joining the names does not establish a one-to-one mapping of the capacity sold to a particular FRR plan.

\capline{Table 7a. Inventory estimates and disclosed sales for 2029/30}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Plant & ICAP & Class proxy & Sale & Sale less proxy\\\midrule
Guernsey & 1,784.6 & 1,338.45 & 1,338 & $-0.45$\\
Waterford & 868.8 & 651.60 & 702 & $+50.40$\\\midrule
Total & 2,653.4 & 1,990.05 & 2,040 & $+49.95$\\\bottomrule
\end{tabular*}
\note{Sources [7,16,19,21,22]. The first column of quantities uses PJM summer ICAP. The proxy is 75\% of that rating. Sale and proxy quantities are in MW UCAP. The sales compare contracted quantities with a full-participation proxy.}

The aggregate proxy is 2.45\% below disclosed sales. Waterford alone is 7.18\% below. The portfolio comparison hides a substantial plant-level difference. Neither result estimates an error distribution. We chose these two existing gas plants because the issuer disclosed their sales. They cannot validate the proxy for other technologies, partial contracts or the eight unmatched additions.

\pro{Changing the denominator}Talen gives a summer rating of 1,836 MW at Guernsey, 51.4 MW above the inventory, and describes Waterford as an 869 MW facility. Using those two figures gives class proxies of 1,377.00 and 651.75 MW. The combined error falls to 11.25 MW because the individual errors now have opposite signs. The unexplained installed increase under the full-rating exercise declines from 2,563.8 to 2,512.2 MW. The conditional exclusion survives both changes.

\callout{\textbf{What the sale establishes.} Existing plants contracted 2,040 MW for the same delivery year in which they appeared on the roster. The disclosures leave the customer unnamed. Neither a measured transfer of 2,040 MW from the auction nor a data-center purchase follows from this evidence.}

\clearpage
\subsection{Separating class ratings from portfolio change}
Reported generation offers fell from 132,577.2 to 127,369.4 MW UCAP. Divide each by corresponding offered ICAP to get aggregate ratios of 76.96\% and 74.88\%. The midpoint identity for the change in a product assigns $-1{,}649.1$ MW to installed volume and $-3{,}558.7$ MW to the ratio. The latter absorbs seasonal reporting, resource selection, composition and performance as well as changes in accreditation.

To isolate one margin, form an index $I_{ij}=\sum_k n_{ik}e_{jk}$ using inventory ICAP $n$ in year $i$ and published class rate $e$ in year $j$. We use nine thermal classes with common ratings across years [16,19]. Exclude dual-fuel combined cycles, for which the common rating is unavailable. For successive years 0 and 1 the schedule component is
\[
 \tfrac12[(I_{01}-I_{00})+(I_{11}-I_{10})].
\]
The remainder reflects changes in class volumes. Removing a fraction of listed ICAP is a sensitivity test for portfolio selection. We separately fix identical names, classes and ratings of summer ICAP across both years.

\capline{Table 8. Change in the thermal inventory index, MW}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
2028/29 to 2029/30&Schedule&Volume&Total\\\midrule
All covered inventory&$-3,181.7$&$-2,740.2$&$-5,921.9$\\
Remove half of listed ICAP&$-3,033.8$&$-3,834.8$&$-6,868.6$\\
Remove all listed ICAP&$-2,886.0$&$-4,929.4$&$-7,815.4$\\
Fixed names, class and ICAP&$-3,042.5$&0&$-3,042.5$\\
Fixed and never listed in pair&$-2,704.7$&0&$-2,704.7$\\\bottomrule
\end{tabular*}
\note{The last row covers 128,831.5 MW ICAP. Each listed share applies to its own year's roster in the first three rows. Index totals use unrounded values.}

The changes in single-fuel combined-cycle and combustion-turbine ratings alone contribute $-1{,}451.2$ and $-934.3$ MW to the first row. For the preceding pair of auctions the schedule term is positive, 4,377.4 MW. The evidence makes a purely compositional explanation of the index untenable. It cannot apportion the observed offer-ratio loss among causes because this inventory differs from the offered portfolio.

\clearpage
\subsection{Why the reliability study gives a smaller number}
PJM's reliability study changes both supply accreditation and the requirement used to procure capacity. Its illustrative 2029/30 comparison holds the portfolio at 203,004 MW ICAP and uses a peak of 171,530 MW. Those inputs belong to a different experiment from the successive auction books. A ratio calculation on offers holds the target fixed. A change to the conversion model can move the target nearly as much as supply.

\capline{Table 9. PJM's coupled model changes for one illustrative year}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Step&Pool factor&FPR&Supply&Target&Balance\\\midrule
Prior model&.7834&.9401&159,033&161,255&$-2,222$\\
Load model updated&.7744&.9324&157,206&159,935&$-2,728$\\
Capacity model updated&.7668&.9232&155,663&158,356&$-2,693$\\\bottomrule
\end{tabular*}
\note{Source [12, Table 2]. The published middle balance differs by 1 MW from subtraction at displayed precision. We preserve the source value and store both calculations.}

Supply falls by 3,370 MW and the target falls by 2,899 MW. That leaves a 471 MW deterioration. The second step alone improves the published balance by 35 MW even as supply falls. Adding the 471 MW to the observed offer change would mix two different comparisons. Using it as a check on the accuracy of the class index would conflate an illustrative reliability portfolio with an inventory of existing units.

\subsection{Retirement, relabeling and attribution}
Rockport 1 and 2 account for the entire 2,617.5 MW of coal ICAP missing by name. PJM permitted deactivation on December 31, 2028 [23]. Miami Fort 7 and 8 retain 510 MW each and change class from coal to steam. Vistra reported plans for gas repowering [24]. The PJM letter and the plan concern future actions. Neither confirms their completion. The area-level must-offer workbook [20] cannot by itself identify affected units.

Clifty Creek and Kyger Creek add 36.5 MW through resizing. Thus coal changes by $-2{,}617.5-1{,}020+36.5=-3{,}601$ MW. Following the same names across classes gives $-2{,}581$ MW in the inventories. Counting the reclassification as a physical loss would overstate that decline by 1,020 MW.

Even if one assumes a nonnegative split of the 4,002 MW increase above obligation into a particular customer's share and every other cause, any amount from zero to 4,002 MW is feasible by assigning the complement elsewhere. Allowing offsetting departures removes even that upper bound on gross switching. Unit-level allocations would narrow the accounting uncertainty. A credible no-contract alternative is still needed for a causal claim.

\newsec{What an RTO could test before adopting a curve}
The relevant comparison starts before a sponsor signs. The auctioneer needs an executable alternative for the same delivery date and service. An eligible 250 MW award can mean an additional 250 MW if A also builds, a loss of 250 MW if it displaces A, or no change if A buys the right back. The publicly observed opening price and baseline quantity can be the same in all three cases. Which comparison matters depends on the intervention. Evaluating the public subsidy requires a baseline in which private buyers remain free to contract.

\subsection{A reporting and evaluation sequence}
\pro{First, measure the actual residual}Publish prior credits, eligible OPL, backup obligations and the charge for each class in aggregated form. Specify whether existing awards can be reassigned. Run the same offers with proportional demand, a quantity shift, a price uplift and a separately funded tranche. Preserve actual locational constraints. A change in who pays can be worthwhile for distributional reasons even if aggregate procurement is unchanged.

\pro{Second, identify the alternative use}Ask whether the contract follows a transfer, whether the customer can redirect funds, and who bears the payment at the margin. Where confidentiality permits, solicit the best alternative bid for the same input and record the binding constraint if the offer cannot proceed. An alternative requiring a new study or a later delivery year should reflect that delay. A higher nominal MW count cannot remedy an infeasible schedule.

\pro{Third, reconcile the awards}Release unused annual and winter volumes on disjoint areas, subject to confidentiality thresholds. Publish anonymized persistent resource identifiers with committed shares, prior offers, accreditation bases and effective change dates. A secure review can link those records to project substitutions and retirements. The two decisive checks are whether the replaced project was viable and whether a withdrawn MW would have been available to RPM.

\subsection{Conclusion}
The same transaction can raise regional credit, reduce local credit and transfer an existing resource between buyers. Each proposition requires a different comparison. In Dominion, a 150 MW withdrawal reverses the local sign even with 500 MW of new summer capability. A 250 MW project can win a buyer's scoring test and still earn too little to keep a transferable input. The location of replacement and the incidence of settlement are therefore indispensable to an evaluation.

The disclosed sales narrow the gap between a resource list and an actual contract. They leave the unchosen alternative unresolved. The public evidence supports screening proposed rules for these failures. Estimating actual construction, reliability and consumer costs requires the additional observations set out in Appendix B.

\appendix
\newsec{Data construction and falsification tests}
\subsection{Auction reconstruction}
The three BRA reports and workbooks are keyed by delivery year [1,2,5,6]. Use the first gross-offer table for the region and its nested areas. Join the annual, summer, winter and matched columns from \emph{BRA Resource Clearing Results}, rows 28--44 for the first two years and 29--46 for the third. All 52 observations satisfy $m_i=\min(S_i,W_i)$ at reported precision. In 2027/28 Table 8 includes 106.5 MW of price-responsive demand in both annual columns. Remove it from both columns for comparison with the workbook. The unused annual amount is unchanged. The three pairs of unused annual and winter MW are $(809.6,591.3)$, $(76.8,870.1)$ and $(515.8,1{,}220.5)$.

The 2029/30 root contains Dominion, PJM West and MAAC. West contains ComEd, ATSI, Dayton and DEOK. ATSI includes Cleveland. Earlier years attach the four western children directly to the root. MAAC contains PL, EMAAC and SWMAAC. EMAAC includes PS, JCPL and DPL South, with PS North within PS. SWMAAC includes BGE and PEPCO. Names are standardized before subtraction. All exclusive remainders are nonnegative. The analysis uses aggregate membership and assumes divisibility. It does not solve transmission power flows, reoptimize existing awards or reproduce PJM's offer acceptance software.

\subsection{How the calculations were challenged}
For each area and six summer quantities the archive gives two complete allocations across exclusive areas. They attain the lower and upper endpoints, including unused winter and annual balances. We compare the recursive test with a separately constructed linear program on 1,350 seeded cases, drawing winter limits and simultaneous local targets. At each common-gain frontier we test the endpoint and the next tenth of a MW, or reject even zero gain if infeasible. The tests produced no disagreement.

A second linear program maximizes the smaller developer gain subject to sponsorship and cash constraints. We compare its sign with the closed form in 1,800 cases. Half concentrate on equality and small changes around it. Additional cases vary operating margins, eligibility, portability, standalone offers, buyer budgets, exit and timing. The sample sizes describe computational coverage. They carry no probability interpretation.

\clearpage
\subsection{Historical restrictions and their failure modes}
For each earlier year compare annual Capacity Performance totals on rows 5 and 11 of PJM's scenario worksheet [25]. Columns D, N and S refer to the region, ComEd and Dominion. Rows 6 and 12 report matched awards. Substituting total cleared quantities would put seasonal substitutions into the inferred annual change. In 2027/28 ComEd gains 661.6 MW in total but only 626.4 MW annually. The other 35.2 MW reflect an increase in matched credit.

The 2027/28 report gives 136,147.6 MW offered in the main table and 136,147.3 MW in the simulation. The same 0.3 MW discrepancy appears in PEPCO and its parents [6]. We retain the entire 17.0 MW as an upper bound on remaining annual supply, conditional on the discrepancy being outside the two focal areas and not hiding larger offsetting changes. The 2028/29 file repeats the prior year in its scenario descriptions. Both regional quantities (138,317.8 and 138,394.6 MW), regional prices (\$325 and \$554.72) and the uncapped ComEd price (\$776.69) match the later report [5]. The supplement keeps the original descriptions. Withholding either file returns that year to Table 1.

For each area we vary the local annual change by $\pm0$, 0.3, 5, 25 and 100 MW around the tabulated value, holding the regional upper allowance fixed. With five summer additions and four area-year pairs this gives 100 cases. A two-variable linear program checks both endpoints of each original and restricted interval in stock and award space.

\subsection{An eligibility sensitivity for 2029/30}
We found no corresponding area-level scenario worksheet for 2029/30 as of December 23. The 16.4 MW of regional headroom cannot locate an offer. Instead, sum the positive differences between winter and existing ICAP in the winter rights list [26]. Outside the ComEd zone this gives 1,090.56 MW. Suppose the list covers all relevant offers, zones map to award locations, and these incremental rights bound winter-only UCAP [4,27]. If the effective outside ceiling may exceed the sum by $q\ge0$, the ComEd unused winter stock must then be at least
\[
 \max\{166.6,\ 1{,}551.5-1{,}090.56-140.9-q\}.
\]
The local-first floor becomes about 375.5 MW at $q=0$, 275.5 MW at $q=100$ and 222.1 MW once $q\ge153.44$. Without priority the minimum gain stays 55.5 MW. The list has a reporting cutoff and records rights in installed MW. We have no unit-level crosswalk proving this ceiling. Table 1 therefore retains the wider information set.

A separate fuel check in [1, Tables 6 and 8] gives a gas offer gap of 515.8 MW, equal to the annual rejection. Wind and water gaps of 1,219.2 and 1.3 MW sum to the winter rejection. Committed FRR appears in both columns and cancels. These equalities check the totals at displayed precision without identifying the locations of the rejected units.

\clearpage
\subsection{Roster construction and source conflicts}
The FRR title dates are 11 November 2025, 2 June 2026 and 10 November 2026. The latest file is linked under 2029/30. Its title and page headers identify that year, while the explanatory paragraph on page 3 refers to 2028/29. We retain it as the 2029/30 roster and flag the conflict. If it is withheld, the new-name test for the last transition and the FRR-filtered inventory comparisons are unavailable. The aggregate accounting, unfiltered inventory and contract results survive.

We read each column in order and join wrapped suffixes before exact uppercase matching with collapsed whitespace. No fuzzy assignment is used. The inventory snapshots dated 25 August 2025, 5 May 2026 and 28 August 2026 contain 1,298, 1,313 and 1,314 numeric rows, respectively. A matched rating is a summer quantity in the inventory. It is not necessarily the maximum share a unit can commit under other definitions or dates. The nine covered classes are coal, nuclear, single-fuel combined cycles, single- and dual-fuel combustion turbines, utility diesel, steam, oil-fired combustion turbines and waste-to-energy steam.

\subsection{Computation and proof scope}
The Lean 4.36.0 development [11] checks rational versions of the projection, two-area feasibility, interval composition, net-loss and contract comparisons, and a discrete payment test. The general tree argument uses mathematical induction in the text. The numerical study separately checks records and optimizations. Appendix C maps the main claims to formal statements. The proofs cannot establish the contractual assumptions or the physical validity of an auction simulation.

\subsection{Availability and disclosures}
The replication archive includes normalized inputs, retrieval addresses, snapshot hashes, calculation scripts, scenario results and proof sources. Its guide identifies manually transcribed fields and provides fresh-run instructions. The third-party reports and workbooks remain subject to their owners' terms.

The author used OpenAI tools for research assistance, drafting, analysis, programming and proof construction. The work is self-funded. The bargaining examples are hypothetical. We use public issuer disclosures and no confidential bids or customer-level metering. The paper and original documentation are offered under CC BY 4.0. Original software and proof sources use the MIT License. No license is asserted over third-party data.

\newsec{What evidence would change the result?}
A useful disclosure gives an analyst the observation that could overturn a conclusion. We distinguish measurements an operator can publish in groups from records that would require protected review. Persistent identifiers allow secure linkage without publishing the names of customers or the losing bids.

\subsection{Quantity and deliverability}
\pro{Seasonal stock}Publish unaccepted annual and winter UCAP by disjoint location along with comparable results for the same offers under the revised rule. This identifies $u_i$ and narrows the award interval. A known local stock still leaves a choice of where to match. A binding local-first rule, or the corresponding dispatch and matching output, distinguishes that choice.

\pro{Net additionality}Link the new award to previous enrollment, withdrawals and replacements with effective dates. Count replacement only where deliverable. A matched prior annual award lowers measured net credit. A metered incremental resource with no prior commitment removes that deduction. Record changes in accredited output separately from changes in the resource's bid.

\pro{The obligation}Report coincident demand, assigned OPL, prior credits, backup terms and applicable scaling factors for a protected customer cohort. These determine whether proportional demand has room for an indivisible offer. A zone-wide adjustment supplies no unique customer share. An observed restoration obligation could eliminate apparent private relief.

\subsection{Contracting and investment}
\pro{The losing project}Require the dated alternative offer, its control of the same input, a viable study path, financing and the earliest feasible operating date. A delayed or unfinanceable alternative can eliminate the displacement result. A comparable executable offer with a higher margin establishes the opportunity cost used in Theorem 1.

\pro{Payment incidence}Reconcile the scoring bid, total settlement, transferable portion, cost of reassignment, reimbursement formula and authority over avoided charges. A nonportable payment affects the retention boundary. Full marginal incidence removes the disagreement interval of Theorem 3. An outside payer authorized to join the bargain changes the financing test.

\pro{Portfolio movements}Match dated interests and contract shares to FRR plans, prior auction offers, deactivations and unit accreditation. Even a verified change in procurement channel needs a credible alternative sale to establish causation. The plant comparison in Table 7a cannot identify which buyer would have prevailed absent the contracts.

\callout{\textbf{Beyond credited MW.} To estimate reliability, rerun chronological adequacy with correlated outages, load flexibility and transmission restrictions under both portfolios. To estimate bills, include payments, offsets, backup costs and incidence by class. A rise in the annual credit measure alone establishes neither outcome.}

\newsec{Formalization and numerical checks}
The development uses rational quantities, except for a cash-grid result in integer cents. We map a market claim to an accounting statement, specify who controls the choice and fix the treatment of equality before proving the comparison. The associated declaration names below omit the common \texttt{Transfer.} prefix. Exact types, hypotheses and transitive axiom reports accompany the source.

\pro{Step 1. Stocks and awards}The variable $u$ is feasible winter stock, while $y$ is the amount used. \id{stockRestriction} eliminates the unknown unused annual remainder. \id{screenedProjection} constructs a stock for every admissible $y$. In the nested model, \id{joint} handles two disjoint targets and \id{combine} and \id{laminarStep} implement the interval operations. The general induction in Proposition 2 extends these operations.

\pro{Step 2. From gross to net}The function \id{localNet} subtracts withdrawals and adds eligible replacements. \id{netDivergence} quantifies over the whole closed award interval and \id{possibleDivergence} quantifies over a single feasible choice. \id{dominionBoundary} proves both directions of the strict cutoff in the example. \id{dominionLoss} encloses every admissible award after a 150 MW withdrawal. These statements take the measured inputs as given.

\pro{Step 3. Choices and payment rules}After \id{withExit}, \id{finiteSponsor} and \id{commitmentConflict} separate entry, release and initial consent, \id{bidWindow} compares the two tie rules. \id{jointSelection} constructs the least feasible incremental bid in Theorem 4. \id{sharedFinance} and \id{outsidePayer} change who can redirect a saving. \id{payAsBidWitness} proves the strict uplift threshold. No equilibrium selection is assumed beyond the stated ranking and trade rules.

\subsection{Independent numerical formulations}
For Theorem 4 a linear program chooses $i$ and maximizes common slack in $V_B-g-i$ and $r-\alpha(i+h-L)$, imposing nonnegative bid and settlement, the budget and weak retention. Positive optimal slack is equivalent to acceptance. We crossed five uplifts, two portable amounts, four settlement differences, three budgets, three cost shares and three service values. All 1,080 classifications agreed with the closed form. Of the 216 feasible cases, 108 had $r<\Delta$. These counts describe the design grid. Changing its spacing changes the counts.

For the seasonal model we also enumerate award splits in tenths of a MW at seven block sizes, varying withdrawal around both sign boundaries and allowing no, external, partial or full local replacement. The 1,396 cases include 90 strict regional gains with a local loss at every feasible allocation. The grids put extra weight on equality and near-equality. None of these counts estimates a market frequency.

\note{The companion archive includes 48 named theorem results, their proof export and replay records. Separate programs reconstruct the historical records and numerical tables. Mechanical checking tests the stated mathematical implications. It cannot determine whether an actual contract satisfies their premises.}

\clearpage
\section*{References and data sources}
\addcontentsline{toc}{section}{References and data sources}
\begingroup\fontsize{9.65}{12.2}\selectfont\setlength{\parskip}{4.8pt}

\refline{1}{PJM Interconnection. \src{https://www.pjm.com/-/media/DotCom/markets-ops/rpm/rpm-auction-info/2029-2030/2029-2030-bra-results-report.pdf}{\emph{2029/2030 Base Residual Auction Report}}. 22 December 2026. Executive summary, Tables 1--6 and 8, and Appendix, p.~17.}
\refline{2}{PJM Interconnection. \src{https://www.pjm.com/-/media/DotCom/markets-ops/rpm/rpm-auction-info/2029-2030/2029-2030-bra-results.xlsx}{\emph{2029/2030 Base Residual Auction Results}}, Summary and resource sheets. See also \src{https://www.pjm.com/-/media/DotCom/markets-ops/rpm/rpm-auction-info/2029-2030/2029-2030-bra-supply-curves.pdf}{\emph{2029/2030 BRA Supply Curves}}, December 2026.}
\refline{3}{PJM Interconnection. \src{https://www.pjm.com/-/media/DotCom/markets-ops/rpm/rpm-auction-info/2029-2030/2029-2030-planning-period-parameters-for-base-residual-auction.xlsx}{\emph{2029/2030 Planning Period Parameters for Base Residual Auction}}, Planning Parameters sheet, revision of 27 October 2026, cells B8, B15--B30 and F53--K53.}
\refline{4}{PJM Interconnection. \src{https://www.pjm.com/-/media/DotCom/documents/manuals/m18.ashx}{\emph{Manual 18: PJM Capacity Market}}, revision 63, effective 24 September 2026. Sections 3.4, 5.7.1--5.7.3, 7.3--7.5 and 9.2--9.3. The online manual may subsequently change.}
\refline{5}{PJM Interconnection. \src{https://www.pjm.com/-/media/DotCom/markets-ops/rpm/rpm-auction-info/2028-2029/2028-2029-bra-results-report.pdf}{\emph{2028/2029 Base Residual Auction Report}}, 14 July 2026, pp.~3 and 13. See also the \src{https://www.pjm.com/-/media/DotCom/markets-ops/rpm/rpm-auction-info/2028-2029/2028-2029-planning-period-parameters-for-base-residual-auction.xlsx}{planning workbook} and \src{https://www.pjm.com/-/media/DotCom/markets-ops/rpm/rpm-auction-info/2028-2029/2028-2029-bra-results.xlsx}{auction workbook} for that delivery year.}
\refline{6}{PJM Interconnection. \src{https://www.pjm.com/-/media/DotCom/markets-ops/rpm/rpm-auction-info/2027-2028/2027-2028-bra-report.pdf}{\emph{2027/2028 Base Residual Auction Report}}, December 2025, Tables 3 and 8. See also the \src{https://www.pjm.com/-/media/DotCom/markets-ops/rpm/rpm-auction-info/2027-2028/2027-2028-bra-results.xlsx}{auction results workbook}.}
\refline{7}{PJM Interconnection. \src{https://www.pjm.com/markets-and-operations/rpm.aspx?p=1}{\emph{Resources Designated in FRR Capacity Plans}}. Delivery years 2027/28, 2028/29 and 2029/30. Dates and the conflicting year on the last page are documented in Appendix A.}
\refline{8}{Hobbs, B.~F., M.-C. Hu, J.~G. I\~n\'on, S.~E. Stoft and M.~P. Bhavaraju. 2007. A Dynamic Analysis of a Demand Curve-Based Capacity Market Proposal: The PJM Reliability Pricing Model. \emph{IEEE Transactions on Power Systems} 22(1), 3--14. \src{https://doi.org/10.1109/TPWRS.2006.887954}{doi:10.1109/TPWRS.2006.887954}.}
\refline{9}{Joskow, P. and J. Tirole. 2006. Retail Electricity Competition. \emph{RAND Journal of Economics} 37(4), 799--815. \src{https://doi.org/10.1111/j.1756-2171.2006.tb00058.x}{doi:10.1111/j.1756-2171.2006.tb00058.x}.}
\refline{10}{Joskow, P. and J. Tirole. 2007. Reliability and Competitive Electricity Markets. \emph{RAND Journal of Economics} 38(1), 60--84. \src{https://doi.org/10.1111/j.1756-2171.2007.tb00044.x}{doi:10.1111/j.1756-2171.2007.tb00044.x}.}
\refline{11}{Lean FRO. \emph{The Lean Language Reference}, version 4.36.0. \src{https://lean-lang.org/doc/reference/4.36.0/ValidatingProofs/}{Validating Proofs} and \src{https://lean-lang.org/doc/reference/4.36.0/External-Kernels/}{External Kernels}. See also the \src{https://github.com/digama0/lean4lean/tree/d0d21c1f65677ea6b6cbf302e3c5f4b5d55c1436}{Lean4Lean source revision} used for the companion proofs.}
\refline{12}{PJM Interconnection. \src{https://www.pjm.com/-/media/DotCom/planning/res-adeq/elcc/2026-pjm-elcc-rrs.pdf}{\emph{2026 PJM Effective Load Carrying Capability and Reserve Requirement Study}}. Tables 2, 26, 38--39, 41--42 and Figure 16.}
\refline{13}{Manski, C. F. 2003. \emph{Partial Identification of Probability Distributions}. Springer. \src{https://doi.org/10.1007/b97478}{doi:10.1007/b97478}.}
\refline{14}{Coase, R. H. 1960. \src{https://doi.org/10.1086/466560}{The Problem of Social Cost}. \emph{Journal of Law and Economics} 3, 1--44.}
\refline{15}{PJM Interconnection. \src{https://www.pjm.com/-/media/DotCom/documents/manuals/m14h.pdf}{\emph{Manual 14H: New Service Requests Cycle Process}}, revision 03, 25 September 2025, \S\S8.7.1--8.7.2. Cited for the distinction between assignment and amendment.}
\refline{16}{PJM Interconnection. \src{https://www.pjm.com/markets-and-operations/rpm.aspx?p=1}{\emph{RPM Existing Resource List}}. Delivery years 2027/28 through 2029/30. Individual download links and file hashes are included in the replication archive.}
\clearpage
\subsection{Resource records, agreements and simulations}

\refline{17}{GE Vernova. 7 June 2023. \src{https://www.gevernova.com/news/press-releases/ge-powered-guernsey-power-station-delivers-18-gw-of-electricity-to-help-coal-to-gas}{Guernsey Power Station commercial operation announcement}.}
\refline{18}{Talen Energy. \src{https://www.talenenergy.com/plant/waterford-energy-center/}{Waterford Energy Center}. Generating technology and turbine configuration, accessed 23 December 2026.}
\refline{19}{PJM Interconnection. Final ELCC class ratings for the \src{https://www.pjm.com/-/media/DotCom/planning/res-adeq/elcc/2027-28-bra-elcc-class-ratings.pdf}{2027/28}, \src{https://www.pjm.com/-/media/DotCom/committees-groups/committees/mrc/2026/20260219/20260219-item-01---1-2028-2029-bra-fpr--irm---presentation.pdf}{2028/29} and \src{https://www.pjm.com/-/media/DotCom/planning/res-adeq/elcc/29-30-bra-elcc-class-ratings.pdf}{2029/30} BRAs. See also [12], Tables 3 and 25.}
\refline{20}{PJM Interconnection. \src{https://www.pjm.com/-/media/DotCom/markets-ops/rpm/rpm-auction-info/requests-for-exception-to-must-offer-requirement-based-on-proposed-deactivation.xls}{\emph{Generator Must Offer Exception Requests for Deactivations and Removal of Capacity Status by DY}}, 3 December 2026 snapshot, 2029/30 sheet.}
\refline{21}{Talen Energy Corporation. \src{https://ir.talenenergy.com/static-files/ab553713-2744-4a95-bf02-3dc75dcd2c2b}{Form 8-K}, filed 12 November 2026, Item 8.01. Agreements dated 9 November 2026.}
\refline{22}{Talen Energy Corporation. \src{https://talenenergy.gcs-web.com/news-releases/news-release-details/talen-signs-750-mw-long-term-capacity-agreement}{Talen Signs 750 MW Long-Term Capacity Agreement}, 11 November 2026. Includes the quantities and terms of the two shorter transactions.}
\refline{23}{PJM Interconnection. \src{https://www.pjm.com/-/media/DotCom/planning/gen-retire/deactivation-notices/rockport-units-1-2-pjm-response.pdf}{Response to the deactivation notice for Rockport units 1 and 2}. The stated permissible deactivation date is 31 December 2028.}
\refline{24}{Vistra Corp. \src{https://www.sec.gov/Archives/edgar/data/1692819/000169281926000025/vistra-20260930.htm}{Form 10-Q for the quarter ended 30 September 2026}. Coal retirements and Miami Fort repowering discussion.}
\refline{25}{PJM Interconnection. Scenario analysis spreadsheets for the \src{https://www.pjm.com/-/media/DotCom/markets-ops/rpm/rpm-auction-info/2027-2028/2027-2028-scenario-analysis.xlsx}{2027/28} and \src{https://www.pjm.com/-/media/DotCom/markets-ops/rpm/rpm-auction-info/2028-2029/2028-2029-scenario-analysis.xlsx}{2028/29} base auctions. Compare annual and matched rows separately. See the simulation footnotes of [5,6] and the documentation in Appendix A.}
\refline{26}{PJM Interconnection. Winter capacity interconnection rights lists for \src{https://www.pjm.com/-/media/DotCom/markets-ops/rpm/rpm-auction-info/2027-2028/2027-2028-winter-cirs.xlsx}{2027/28}, \src{https://www.pjm.com/-/media/DotCom/markets-ops/rpm/rpm-auction-info/2028-2029/2028-2029-winter-cirs.xlsx}{2028/29} and \src{https://www.pjm.com/-/media/DotCom/markets-ops/rpm/rpm-auction-info/2029-2030/2029-2030-winter-cirs.xlsx}{2029/30}. Columns C--E and notes on transitional rights and coverage.}
\refline{27}{PJM Interconnection. \src{https://www.pjm.com/-/media/DotCom/documents/manuals/m21b.ashx}{Manual 21B, PJM Rules and Procedures for Determination of Generating Capability}, revision 06, effective 18 November 2026, \S4.3. Applicable interconnection limits and calculation of accredited UCAP.}

\endgroup
\end{document}